\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An XOR of two majorities needs Omega(log N) gates in depth-two threshold circuits with arbitrary weights},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\GT}{\mathrm{GT}}
\newcommand{\relu}{\mathrm{relu}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\E}{\mathbb{E}}
\title{An XOR of two majorities needs $\Omega(\log N)$ gates in depth-two threshold circuits with arbitrary weights}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every depth-two circuit of linear threshold gates computing $F_N(x,y)=\MAJ_N(x)\oplus\MAJ_N(y)$, $x,y\in\{0,1\}^N$, with arbitrary real weights and thresholds at both levels, has $\Omega(\log N)$ bottom gates that read both $x$ and $y$. Maass, Schnitger and Sontag introduced $F_N$ to separate sigmoid from threshold circuits (five sigmoid gates compute it); their proof gives $\Omega(\log\log N/\log\log\log N)$ gates. A circuit with $O(\log^2N)$ bottom gates exists. For the XOR of two comparisons of $n$-bit numbers the same method gives $\Omega(n/\log n)$ bottom gates reading both comparisons, against an upper bound of $2n+2$ such gates. The proof takes a second difference of the output gate's weighted sum under two input swaps, which removes the output threshold and the gates that read one input, and finds by random restrictions a point where the second difference of every remaining bottom gate vanishes. For comparisons, each restriction is compared with a shadow that shares less than one block with it on average, and an entropy bound for weighted sums of random bits keeps the restriction cheap.
\end{abstract}

\section{Introduction}

A \emph{depth-two threshold circuit} (a THR$\circ$THR circuit) on input bits $w\in\{0,1\}^M$ has bottom gates $h_i(w)=[\langle\alpha_i,w\rangle\ge\theta_i]$, $i=1,\dots,K$, and outputs $[\sum_i\omega_ih_i(w)\ge\vartheta]$; all weights and thresholds $\alpha_i\in\R^M$, $\theta_i,\omega_i,\vartheta\in\R$ are arbitrary. Here and below $[P]$ is $1$ if the statement $P$ holds and $0$ otherwise, and $1[P]$ means the same. The $h_i$ form the bottom layer, and the output gate thresholds their weighted sum. A bottom gate \emph{reads} a block of input bits if it has a nonzero weight on at least one bit of the block.

Maass, Schnitger and Sontag~\cite{MSS91} introduced
\[
F_N(x,y)=\MAJ_N(x)\oplus\MAJ_N(y),\qquad x,y\in\{0,1\}^N,\qquad \MAJ_N(x)=[\,|x|\ge\theta\,],
\]
where $|x|$ is the number of ones; the proof of~\cite[Thm.~2.2]{MSS91} uses $\theta=\lceil N/2\rceil$, and we allow every integer $\theta\in[N/2,N/2+1]$. They showed that $F_N$ is computed with separation $\Omega(1/N^2)$ (the real-valued output is at least that far from $1/2$, on the correct side) by a depth-two circuit of $5$ sigmoid gates (a sigmoid gate outputs $1/(1+e^{-t})$ of its weighted input $t$) ($4$ bottom gates and a sigmoid output gate)~\cite[Thm.~2.2]{MSS91}, while no family of constant-size depth-two threshold circuits with unrestricted weights computes it~\cite[Thm.~3.1]{MSS91}. Their proof gives $\Omega(\log N/\log\log N)$ gates when the output gate has weights $\pm1$, and $\Omega(\log\log N/\log\log\log N)$ gates for unrestricted weights~\cite[p.~774]{MSS91}; the long version~\cite{MSS94} prints the same two bounds, and later works state the result as a non-constant~\cite{SO03} or an $\omega(1)$~\cite{LRWW26} lower bound.

\begin{theorem}\label{thm:A}
Let $N\ge3$ and let $\theta$ be an integer with $N/2\le\theta\le N/2+1$. Let a THR$\circ$THR circuit with arbitrary real weights and thresholds compute $F_N$, and let $k$ of its bottom gates have a nonzero weight on $x$ and a nonzero weight on $y$. Then
\[
k\ \ge\ \Big(\frac1{4.644}-o(1)\Big)\log_2N\qquad\text{as }N\to\infty,
\]
where the $o(1)$ term depends only on $N$.
\end{theorem}

\paragraph{Scope.} Only bottom gates that read both $x$ and $y$ are counted; gates that read one half are not, so the bound also holds for the total number of bottom gates. The constant $1/4.644$ (a rounding down of $1/(2\log_25)$, as $2\log_25=4.6438\ldots$) holds up to the $o(1)$ term as $N\to\infty$; Theorem~\ref{thm:majlog} is an explicit inequality for every $N\ge3$. With Proposition~\ref{prop:C}(a), the bottom-gate count of $F_N$ lies between $\Omega(\log N)$ and $O(\log^2N)$; the theorem does not give a lower bound for sigmoid or ReLU circuits (five sigmoid gates~\cite{MSS91}, and three ReLU units followed by a threshold gate, Proposition~\ref{prop:C}(b), suffice), nor for an XOR of two arbitrary threshold functions.

The method also applies to comparisons. For $a,b\in\{0,1\}^n$ let $\GT_n(a,b)=[\sum_j2^{j-1}a_j\ge\sum_j2^{j-1}b_j]$.

\begin{theorem}\label{thm:B}
Let a THR$\circ$THR circuit with arbitrary real weights and thresholds compute $\GT_n(a^1,b^1)\oplus\GT_n(a^2,b^2)$ on $(a^1,b^1,a^2,b^2)\in(\{0,1\}^n)^4$, and let $k$ of its bottom gates read both pairs $(a^1,b^1)$ and $(a^2,b^2)$. Then $n\le3\lfloor k(2\log_2k+8.5883)\rfloor+2$ and $k>(n-2)/(6\log_2n+25.765)$ for every $n\ge1$; in particular $k\ge(1/6-o(1))\,n/\log_2n$ as $n\to\infty$.
\end{theorem}

Theorem~\ref{thm:lipin} in Appendix~\ref{app:gt} proves this, in the form of an explicit inequality between $n$ and $k$, and for every circuit that represents a product of two odd functions with values $\pm1$ of the digit differences $a^t-b^t$ on the inputs where both differences are nonzero (Definition~\ref{def:rep}). On those inputs $\GT_n(a^1,b^1)\oplus\GT_n(a^2,b^2)=[g_1g_2=-1]$, where $g_t$ is the sign of $\sum_j2^{j-1}(a^t_j-b^t_j)$, which is odd in $a^t-b^t$.

\begin{proposition}\label{prop:C}
(a) For every $N\ge1$ and every integer $\theta\in[N/2,N/2+1]$, $F_N$ has a THR$\circ$THR circuit with at most $4\lceil\log_2(N+4)\rceil^2$ bottom gates, each of the form $[\alpha|x|+\beta|y|\ge\gamma]$, and output weights $\pm1$. (b) $F_N$ and $\GT_n\oplus\GT_n$ are each computed by three ReLU units ($\relu(t)=\max(t,0)$) followed by a threshold gate. (c) $\GT_n\oplus\GT_n$ has a THR$\circ$THR circuit with $2n+4$ bottom gates, of which $2n+2$ read both pairs.
\end{proposition}

\paragraph{The idea.} Both lower bounds are proved in five steps.
\begin{enumerate}[(1)]
\item \emph{Second difference} (Section~\ref{sec:four}). A majority, written in pairs of bits, and a comparison both change sign when the two strings of a pair are swapped, provided there is no tie (the signed sum of the pair differences is nonzero for the majority, and the two numbers differ for the comparison). So at every such input the alternating sum of the output gate's weighted sum $\sum_i\omega_ih_i$ over the four points obtained by the two swaps $a^t\leftrightarrow b^t$ is nonzero, with a sign fixed by the function (Lemma~\ref{lem:fourpoint}). This alternating sum cancels the output threshold and every bottom gate that reads only one pair, so it suffices to find one input at which the second difference of every remaining bottom gate vanishes, whatever the output weights.
\item \emph{Triangle inequality} (Lemma~\ref{lem:fourpoint}(a)). Write a bottom gate's weighted input minus its threshold as $u+v+\kappa$, where the first swap negates $u$, the second negates $v$, and both fix $\kappa$. The gate's second difference is $0$ unless $|\kappa|$ lies between $\big||u|-|v|\big|$ and $|u|+|v|$.
\item \emph{Restriction and pinning} (Section~\ref{sec:restrict}). A random restriction leaving one free position in each block, as in Kane and Williams~\cite{KW16}, makes every $\kappa$ almost constant on a large family of free assignments (settings of the free positions), at a small entropy cost (a \emph{pinning}, Definition~\ref{def:pin}, groups the free assignments into classes on which a gate's weighted sum varies little; its cost is the entropy of the class): the class of a uniformly random free assignment has entropy $O(\log C/C^2)$ bits per gate for $F_N$ when $\kappa$ is pinned to a window of order $C$ times its standard deviation (Section~\ref{sec:maj}), and, for comparisons, less than $2\log_2(1/\rho)+5.42$ bits per gate and pair on average over the gates at a suitable restriction, for any $\rho<1/k$ and whatever $n$ (Appendix~\ref{app:gt}). There each restriction is compared with a \emph{shadow}, a restriction whose pinning width is no larger and which agrees with it in fewer than $5/6$ parts on average (Lemma~\ref{lem:shadow}), and the entropy of a rounded sum of random signs is bounded by twice the logarithm of the reciprocal of its largest small-ball probability (the largest probability of an interval of a given length) plus a constant, when that length is at most a fixed multiple of the rounding width.
\item \emph{Pigeonhole on circles} (Lemma~\ref{lem:restrict}). Cutting a circle per gate into $A_2$ (pair $2$) and $A_1$ (pair $1$) arcs (numbers fixed in Definition~\ref{def:arcs}) splits the family into at most $A_2^k$ and $A_1^k$ cells, such that whenever the free sets of each pair lie in one cell, every gate violates the triangle inequality of step (2). The admissible arc counts depend on how far the midpoint of $\kappa$ is from $0$ relative to the pinning width (Definition~\ref{def:arcs}).
\item \emph{Counting.} For $F_N$ the contradiction needs two free sets of different sizes in one cell. The pinning costs $o(k)$ bits, so the family keeps $2^{m-o(k)}$ subsets of an $m$-set, hence sets of at least $2^{-o(k)}\sqrt m$ distinct sizes (Lemma~\ref{lem:binom}); this exceeds the number of cells unless $k=\Omega(\log m)$. For comparisons any two distinct free sets will do, so the family only needs more members than there are cells.
\end{enumerate}

\paragraph{Credit and priority.} The function $F_N$, its sigmoid circuit and the earlier bounds are due to Maass, Schnitger and Sontag~\cite{MSS91,MSS94}, whose proof combines random restrictions with the discriminator lemma of Hajnal, Maass, Pudl\'ak, Szegedy and Tur\'an~\cite[Lemma~3.3]{HMPST93}. The restriction distribution (all but one position of each block fixed at random) is that of Kane and Williams~\cite[Lemma~1.1]{KW16}, and Lemma~\ref{lem:avgsb} is a small-ball form of their lemma. The bound on the overlap of a restriction with its shadow (Lemma~\ref{lem:shadow}) rests on Ahlswede and Khachatrian's diametric theorem~\cite{AK98}, and Lemma~\ref{lem:cell} runs Li's coupling for weighted sums of random bits~\cite[proof of Thm.~1.4]{Li26} on cells of a fixed width instead of single values. Lemma~\ref{lem:binom} is the central binomial estimate. The first case of the proof of Lemma~\ref{lem:k0} rests on Erd\H{o}s's bound for the Littlewood--Offord problem~\cite{Erd45}, and the Berry--Esseen constant used in its second case is Tyurin's~\cite{Tyu09}. For the decomposition of a comparison by its highest differing bit, used for Proposition~\ref{prop:C}(c), see e.g.~\cite{AM05}.

Theorems~\ref{thm:A} and~\ref{thm:B} first appeared, with weaker bounds, in version~1 of this note (hexagon:2612.02970v1, 16 December 2026); the Status section lists what each version changed. To our knowledge, both theorems are new: we know of no published lower bound for $F_N$ above that of~\cite{MSS91}, and no super-constant gate lower bound for an XOR of two comparisons in depth-two threshold circuits with arbitrary weights.

\paragraph{Related bounds.} DasGupta and Schnitger~\cite[Thm.~4.1]{DS92} prove that threshold networks of any depth computing unary squaring need $\Omega(\log n)$ gates, while constantly many sigmoid gates suffice. For THR$\circ$THR circuits with arbitrary weights, Kane and Williams~\cite[Thm.~1.1]{KW16} prove that Andreev's function on $n$ input bits needs $\Omega(n^{3/2}/\log^3n)$ gates, even to agree with it on a $(1/2+\Omega(1))$-fraction of the inputs, and Chen, Tal and Wang~\cite[Thm.~1.1]{CTW26} prove that for every constant $\varepsilon\in(0,1)$ some function in $\mathrm{E}^{\mathrm{NP}}$ (computable in time $2^{O(n)}$ with an NP oracle) has no such circuit with $n^{2.5-\varepsilon}$ gates. For inner product mod $2$, gate complexity $\Theta(n)$ in threshold circuits of any depth, and hence a linear lower bound for THR$\circ$THR circuits, is older (see~\cite[Sec.~2]{KW16}). Theorem~\ref{thm:B} is weaker than the last three of these bounds as a function of $n$; it is within a factor $O(\log n)$ of the $2n+2$ bottom gates reading both pairs in the circuit of Proposition~\ref{prop:C}(c). Roychowdhury, Orlitsky and Siu~\cite{ROS94} bound the size of generalized symmetric circuits for comparison with polynomially bounded integer weights.

\section{The four-point lemma}\label{sec:four}

Throughout, inputs are $z=(a^1,b^1,a^2,b^2)\in(\{0,1\}^n)^4$; pair $t$ is $(a^t,b^t)$, $\delta^t_j=a^t_j-b^t_j$ and $\sigma^t_j=a^t_j+b^t_j$. The \emph{swap} $\tau_t$ exchanges $a^t$ and $b^t$; it maps $\delta^t$ to $-\delta^t$ and fixes $\sigma^1,\sigma^2$ and the other pair. A bottom gate $h(z)=[\sum_{t,j}(\alpha^t_ja^t_j+\beta^t_jb^t_j)\ge\theta]$ has \emph{antisymmetric weights} $c^t_j=(\alpha^t_j-\beta^t_j)/2$ and \emph{symmetric weights} $s^t_j=(\alpha^t_j+\beta^t_j)/2$, and
\[
\textstyle\sum_{t,j}(\alpha^t_ja^t_j+\beta^t_jb^t_j)-\theta=u+v+\kappa,\quad u=\langle c^1,\delta^1\rangle,\ v=\langle c^2,\delta^2\rangle,\ \kappa=\langle s^1,\sigma^1\rangle+\langle s^2,\sigma^2\rangle-\theta.
\]
So $\tau_1$ negates $u$ and fixes $v,\kappa$; $\tau_2$ negates $v$ and fixes $u,\kappa$. The \emph{second difference} of $h$ is $G_h(z)=h(z)-h(\tau_1z)-h(\tau_2z)+h(\tau_1\tau_2z)$. In short: $u$ and $v$ are the parts of the form that the two swaps negate, $\kappa$ is the part both swaps fix, and $G_h$ is the alternating sum of $h$ over the four swapped inputs.

\begin{definition}\label{def:rep}
Let $\Delta_t\subseteq\{-1,0,1\}^n\setminus\{0\}$ with $\Delta_t=-\Delta_t$, let $g_t:\Delta_t\to\{\pm1\}$ be odd ($g_t(-\delta)=-g_t(\delta)$), $\Omega=\{z:\delta^1\in\Delta_1,\ \delta^2\in\Delta_2\}$ and $g(z)=g_1(\delta^1)g_2(\delta^2)$. A THR$\circ$THR circuit \emph{represents $g$ on $\Omega$} if its output is $[g(z)=1]$ for every $z\in\Omega$, or $[g(z)=-1]$ for every $z\in\Omega$.
\end{definition}

For example, the majority case (Section~\ref{sec:maj}) uses $\Delta_t=\{\delta:\sum_j\delta_j\ne0\}$ and $g_t(\delta)$ the sign of $\sum_j\delta_j$; the comparison case (Appendix~\ref{app:gt}) uses all nonzero $\delta$ and $g_t(\delta)$ the nonzero digit of $\delta$ with the largest index.

\begin{lemma}[four-point lemma]\label{lem:fourpoint}
(a) If $|\kappa(z)|>|u(z)|+|v(z)|$ or $|\kappa(z)|<\big||u(z)|-|v(z)|\big|$, then $G_h(z)=0$. If $h$ does not read pair $1$ or does not read pair $2$, then $G_h\equiv0$.
(b) If a THR$\circ$THR circuit with bottom gates $h_1,\dots,h_K$ and output weights $\omega_i$ represents $g$ on $\Omega$, then either $g(z)\sum_i\omega_iG_{h_i}(z)>0$ for every $z\in\Omega$, or $g(z)\sum_i\omega_iG_{h_i}(z)<0$ for every $z\in\Omega$.
\end{lemma}

\begin{proof}
(a) At the four points $z,\tau_1z,\tau_2z,\tau_1\tau_2z$ the form takes the values $\kappa+u+v$, $\kappa-u+v$, $\kappa+u-v$, $\kappa-u-v$. So $G_h=[\kappa+u+v\ge0]-[\kappa-u+v\ge0]-[\kappa+u-v\ge0]+[\kappa-u-v\ge0]$. If $u=0$ or $v=0$ the four terms cancel in pairs. Otherwise put $\xi_1=|u|$, $\xi_2=|v|$; the terms entering $G_h$ with sign $+$ are $\kappa\pm(\xi_1+\xi_2)$ if $uv>0$ and $\kappa\pm(\xi_1-\xi_2)$ if $uv<0$, so
$G_h=\operatorname{sign}(uv)\big([\kappa+\xi_1+\xi_2\ge0]+[\kappa-\xi_1-\xi_2\ge0]-[\kappa+\xi_1-\xi_2\ge0]-[\kappa-\xi_1+\xi_2\ge0]\big)$.
If $|\kappa|>\xi_1+\xi_2$ the four brackets are equal. If $|\kappa|<|\xi_1-\xi_2|$, say $\xi_1>\xi_2$, the brackets are $1,0,1,0$. In both cases $G_h=0$. If $h$ does not read pair $1$, then $h\circ\tau_1=h$ and $G_h=0$; likewise for pair $2$.
(b) Lowering $\vartheta$ by less than the least positive gap between $\vartheta$ and the finitely many values of $\Phi(z)=\sum_i\omega_ih_i(z)$ (by any amount if there is none) changes no output and makes $\Phi(z)\ne\vartheta$ everywhere. Then $\operatorname{sign}(\Phi(z)-\vartheta)$ equals $g(z)$ on all of $\Omega$ or $-g(z)$ on all of $\Omega$; replacing $g_1$ by $-g_1$ if needed (which exchanges the two alternatives in (b)), we may assume the former. $\Omega$ is closed under $\tau_1,\tau_2$, and $g(\tau_1z)=g(\tau_2z)=-g(z)$, $g(\tau_1\tau_2z)=g(z)$. The four numbers $\Phi-\vartheta$ at $z,\tau_1z,\tau_2z,\tau_1\tau_2z$ therefore have signs $g,-g,-g,g$, and their alternating sum, which is $\sum_i\omega_iG_{h_i}(z)$, has sign $g(z)$.
\end{proof}

\begin{lemma}[normal form]\label{lem:normal}
Changing only the thresholds of the bottom gates, and without changing the function of any gate, one can make every bottom gate satisfy: no value of its form equals its threshold, and $\kappa(z)\ne0$ for every input $z$.
\end{lemma}

The normal form is used to rule out $\kappa=0$, where Lemma~\ref{lem:fourpoint}(a) gives no information if $|u|=|v|$.

\begin{proof}
For one gate let $\gamma>0$ be less than the least positive difference between $\theta$ and a form value below it (any $\gamma>0$ if there is none). Every $\theta'\in(\theta-\gamma,\theta)$ gives the same function, and only finitely many $\theta'$ violate one of the two conditions (the form values, and the values of $\langle s^1,\sigma^1\rangle+\langle s^2,\sigma^2\rangle$).
\end{proof}

\section{Restrictions and pinning}\label{sec:restrict}

\paragraph{Setting.} After all but one position of each block is fixed, a gate sees the free bits only through the subsets $S_t,T_t$ of free positions where $a^t$ and $b^t$ are $1$. Formally, fix integers $1\le m\le n$ and $b\ge1$ and a partition of $[n]$ into $m$ parts of size at least $b$ (the part size $b$ is unrelated to the strings $b^t$); it is used in both pairs, so there are $2m$ parts in all. A random \emph{alive set} $B=(B_1,B_2)$ picks one uniform position from each part, independently ($B_t\subseteq[n]$, $|B_t|=m$). Given $B$, independent uniform signs $\varepsilon_{t,j}$ ($j\notin B_t$) fix $a^t_j=b^t_j=(1+\varepsilon_{t,j})/2$. For $S_t,T_t\subseteq B_t$ let $z(S_1,T_1,S_2,T_2)$ be the input that agrees with the fixed positions and has $a^t=1_{S_t}$, $b^t=1_{T_t}$ on $B_t$; then $\delta^t=1_{S_t}-1_{T_t}$ (zero off $B_t$). For a gate $h_i$ with weights $c^{i,t},s^{i,t}$ and threshold $\theta_i$ put $\varepsilon^S_j=2\cdot1_S(j)-1$ and
\[
\zeta_{i,t}(S)=\sum_{j\in B_t}s^{i,t}_j\varepsilon^S_j,\quad X_{B,i}=\sum_{t}\sum_{j\notin B_t}s^{i,t}_j\varepsilon_{t,j},\quad \kappa^0_i=\sum_{t,j}s^{i,t}_j-\theta_i,\quad\lambda_{i,t}(S)=\sum_{j\in S}c^{i,t}_j.
\]
At a fixed position $\sigma^t_j=1+\varepsilon_{t,j}$; at an alive one $\sigma^t_j=1_{S_t}(j)+1_{T_t}(j)=1+\frac12(\varepsilon^{S_t}_j+\varepsilon^{T_t}_j)$. Hence at $z=z(S_1,T_1,S_2,T_2)$
\begin{equation}\label{eq:decomp}
\kappa_i(z)=\kappa^0_i+X_{B,i}+\tfrac12\textstyle\sum_{t=1,2}\big(\zeta_{i,t}(S_t)+\zeta_{i,t}(T_t)\big),
\end{equation}
$u_i=\lambda_{i,1}(S_1)-\lambda_{i,1}(T_1)$ and $v_i=\lambda_{i,2}(S_2)-\lambda_{i,2}(T_2)$, and the swaps map $z(S_1,T_1,S_2,T_2)$ to $z(T_1,S_1,S_2,T_2)$ and $z(S_1,T_1,T_2,S_2)$, with the same $\kappa_i$ (by~\eqref{eq:decomp}, $\kappa_i$ depends on $S_t,T_t$ only through $\zeta_{i,t}(S_t)+\zeta_{i,t}(T_t)$).

For a real random variable $X$ and $w\ge0$ let $Q(X,w)=\sup_{x\in\R}\Pr[|X-x|\le w]$ (here over the signs $\varepsilon$), the largest probability that $X$ falls in a closed interval of length $2w$.

\begin{definition}[pinning]\label{def:pin}
A \emph{pinning} of gate $i$ assigns to every alive set $B$ and $t\in\{1,2\}$ a partition $\cP_{i,t}(B)$ of the subsets of $B_t$ and a number $w_{i,t}(B)\ge0$ such that on every class $\zeta_{i,t}$ takes values in a half-open interval of length $w_{i,t}(B)$ if $w_{i,t}(B)>0$, and is constant if $w_{i,t}(B)=0$. Its \emph{costs} are the entropies $\mathrm{cost}_{i,t}(B)=H(\cP_{i,t}(B))$ (in bits, of the class of a uniform random $S\subseteq B_t$), its \emph{width} is $W_i(B)=w_{i,1}(B)+w_{i,2}(B)$, and for a real $\gamma\ge1$ its \emph{charge at level $\gamma$} is $p_i(B)=Q(X_{B,i},\gamma W_i(B))$ if $W_i(B)>0$ and $p_i(B)=0$ otherwise.
\end{definition}

A pinning coarsens the free assignments so that each $\zeta_{i,t}$ is nearly constant on a class; the cost is the entropy of the class of a uniformly random subset (its average self-information, in bits), and the charge bounds the probability, over the fixed signs, that the midpoint value $\kappa^*_i$ of $\kappa_i$ comes within $\gamma$ times the width $W_i$ of $0$ (see the proof below).

\begin{definition}[arc scheme]\label{def:arcs}
An \emph{arc scheme} is a tuple $(\gamma,A_1,A_2,\nu_1,\nu_2)$ of a real $\gamma\ge1$, integers $A_1\ge3$ and $A_2\ge2$, and reals $\nu_1,\nu_2>0$ with
\begin{equation}\label{eq:arcs}
\nu_1+\nu_2\le1-\tfrac1{2\gamma},\qquad (A_1-1)\nu_1-\nu_2\ge1+\tfrac1{2\gamma},\qquad (A_2-1)\big(1-\tfrac2{A_1}\big)\nu_2\ge1+\tfrac1{2\gamma}.
\end{equation}
These are the conditions that the four cases of the conclusion of Lemma~\ref{lem:restrict} use: $\nu_2$ and $\nu_1$ are the arc lengths for pairs $2$ and $1$ in units of $r_i$ there. For example, $(1,8,9,\frac14,\frac14)$ is an arc scheme (the three inequalities read $\frac12\le\frac12$, $\frac32\ge\frac32$, $\frac32\ge\frac32$), and so is $(5,5,5,\frac25,\frac12)$ ($0.9\le0.9$, $1.1\ge1.1$, $1.2\ge1.1$).
\end{definition}

\begin{lemma}[restriction lemma]\label{lem:restrict}
Let a THR$\circ$THR circuit have bottom gates $h_1,\dots,h_K$ in normal form (Lemma~\ref{lem:normal}), let $I$ be the set of those reading both pairs, $k=|I|\ge1$, fix the Setting, an arc scheme $(\gamma,A_1,A_2,\nu_1,\nu_2)$ and a pinning of every $i\in I$, take the charges at level $\gamma$, and let $\Lambda\ge0$ satisfy
\begin{equation}\label{eq:star}
\Pr_B\Big[\textstyle\sum_{i\in I}\mathrm{cost}_{i,1}(B)>\Lambda\ \text{ or }\ \sum_{i\in I}\mathrm{cost}_{i,2}(B)>\Lambda\Big]+\sum_{i\in I}\E_B\,p_i(B)<1.
\end{equation}
Then there are $B$, signs $\varepsilon$ and families $\cF_t$ of subsets of $B_t$ with $|\cF_t|\ge2^{m-\Lambda}$ ($t=1,2$) such that: $\cF_2$ has a partition into at most $A_2^k$ cells, and for any $S_2,T_2$ in one cell, $\cF_1$ has a partition (which may depend on $S_2,T_2$) into at most $A_1^k$ cells, such that for any $S_1,T_1$ in one cell every bottom gate has $G_{h_i}(z)=0$ at $z=z(S_1,T_1,S_2,T_2)$.
\end{lemma}

In words: the first term of~\eqref{eq:star} is the probability that the alive set makes the pinning too expensive, and the second bounds the probability that some gate's $\kappa_i$ comes close to $0$; if their sum is below $1$, two large families of free assignments and few cells make every gate's second difference vanish whenever the free sets of each pair lie in one cell. The proof uses~\eqref{eq:star} only in its first paragraph, to choose an alive set $B$ with $\sum_{i\in I}\mathrm{cost}_{i,t}(B)\le\Lambda$ for $t=1,2$ and $\sum_{i\in I}p_i(B)<1$; the rest of the proof applies to every such $B$, so the conclusion holds whenever such a $B$ exists; Corollary~\ref{cor:contra}, whose proof uses only this conclusion, then holds for this $B$ as well.

\begin{proof}
\emph{Choice of $B$.} If every $B$ with $\sum_i\mathrm{cost}_{i,1}(B)\le \Lambda$ and $\sum_i\mathrm{cost}_{i,2}(B)\le \Lambda$ had $\sum_ip_i(B)\ge1$, then $\sum_i\E p_i\ge\Pr[\text{both sums}\le \Lambda]$, against~\eqref{eq:star}. Fix such a $B$ with $\sum_ip_i(B)<1$.

\emph{Families.} For $S\subseteq B_t$ the joint label $(\text{class of }S\text{ in }\cP_{i,t}(B))_{i\in I}$ has entropy at most $\sum_i\mathrm{cost}_{i,t}(B)\le \Lambda$ by subadditivity, so some label has probability at least $2^{-\Lambda}$; let $\cF_t$ be the subsets of $B_t$ with that label, so $|\cF_t|\ge2^{m-\Lambda}$. For $S_t,T_t\in\cF_t$ each $\zeta_{i,t}$ lies in a fixed interval $[\alpha_{i,t},\alpha_{i,t}+w_{i,t})$ (or equals $\alpha_{i,t}$), so by~\eqref{eq:decomp} $\kappa_i=\kappa^0_i+X_{B,i}+\eta_i$ with $\eta_i\in[\bar\alpha_i,\bar\alpha_i+W_i)$, $\bar\alpha_i=\alpha_{i,1}+\alpha_{i,2}$ (and $\eta_i=\bar\alpha_i$ if $W_i=0$).

\emph{Signs.} For $W_i>0$ put $\kappa^*_i=\kappa^0_i+X_{B,i}+\bar\alpha_i+W_i/2$ and call gate $i$ good if $|\kappa^*_i|>\gamma W_i$. Gate $i$ is bad, $|\kappa^*_i|\le\gamma W_i$, exactly when $X_{B,i}$ lies in a closed interval of length $2\gamma W_i$ that depends on $B$ only, which has probability at most $p_i(B)$. As $\sum_ip_i(B)<1$, some $\varepsilon$ makes every gate with $W_i>0$ good; fix it. For such a gate put $r_i=|\kappa^*_i|$; then $|\kappa_i-\kappa^*_i|\le W_i/2<r_i/(2\gamma)$ on $\cF_1\times\cF_1\times\cF_2\times\cF_2$. For $W_i=0$, $\kappa_i=\kappa^0_i+X_{B,i}+\bar\alpha_i$ is the same at all these points and is nonzero by the normal form; put $r_i=|\kappa_i|$. In both cases, with $r^-_i=(1-\frac1{2\gamma})r_i$ and $r^+_i=(1+\frac1{2\gamma})r_i$, $|\kappa_i(z)|\in(r^-_i,r^+_i)$ at every $z=z(S_1,T_1,S_2,T_2)$ with $S_t,T_t\in\cF_t$.

\emph{Pair 2.} For $i\in I$ cut the circle $\R/(A_2\nu_2r_i)\Z$ into $A_2$ half-open arcs of length $\nu_2r_i$ and label $S\in\cF_2$ by the arcs containing $\lambda_{i,2}(S)$, $i\in I$: at most $A_2^k$ cells. If $S_2,T_2$ share a cell, then $v_i=\lambda_{i,2}(S_2)-\lambda_{i,2}(T_2)=q\cdot A_2\nu_2r_i+e$ with $q\in\Z$, $|e|<\nu_2r_i$, so $V_i:=|v_i|<\nu_2r_i$ (if $q=0$) or $V_i>(A_2-1)\nu_2r_i$ (if $q\ne0$); as $A_2\ge2$, at most one of the two holds.

\emph{Pair 1.} Given such $S_2,T_2$, label $S\in\cF_1$ by the arc containing $\lambda_{i,1}(S)$, using $A_1$ arcs of length $\nu_1r_i$ on $\R/(A_1\nu_1r_i)\Z$ if $V_i<\nu_2r_i$ and $A_1$ arcs of length $2V_i/A_1$ on $\R/(2V_i)\Z$ if $V_i>(A_2-1)\nu_2r_i$: at most $A_1^k$ cells. If $S_1,T_1$ share a cell, the same computation gives $|u_i|<\nu_1r_i$ or $|u_i|>(A_1-1)\nu_1r_i$ in the first case, and $|u_i|<2V_i/A_1$ or $|u_i|>(2-2/A_1)V_i$ in the second.

\emph{Conclusion.} At $z=z(S_1,T_1,S_2,T_2)$, with $|\kappa_i|\in(r^-_i,r^+_i)$ and by~\eqref{eq:arcs}: if $V_i<\nu_2r_i$ and $|u_i|<\nu_1r_i$ then $|u_i|+V_i<(\nu_1+\nu_2)r_i\le r^-_i<|\kappa_i|$; if $V_i<\nu_2r_i$ and $|u_i|>(A_1-1)\nu_1r_i$ then $|u_i|-V_i>((A_1-1)\nu_1-\nu_2)r_i\ge r^+_i>|\kappa_i|$; if $V_i>(A_2-1)\nu_2r_i$ and $|u_i|<2V_i/A_1$ then $V_i-|u_i|>(1-2/A_1)V_i>(1-2/A_1)(A_2-1)\nu_2r_i\ge r^+_i>|\kappa_i|$; if $V_i>(A_2-1)\nu_2r_i$ and $|u_i|>(2-2/A_1)V_i$ then $|u_i|-V_i>(1-2/A_1)V_i>r^+_i>|\kappa_i|$ (here $1-2/A_1>0$ as $A_1\ge3$). By Lemma~\ref{lem:fourpoint}(a), $G_{h_i}(z)=0$ for $i\in I$, and $G_{h_i}\equiv0$ for $i\notin I$.
\end{proof}

\begin{corollary}\label{cor:contra}
Suppose in addition that the circuit represents $g$ on $\Omega$ (Definition~\ref{def:rep}). Then at least one of the following fails: (i) every partition of $\cF_2$ into at most $A_2^k$ cells has a cell containing $S_2,T_2$ with $1_{S_2}-1_{T_2}\in\Delta_2$; (ii) every partition of $\cF_1$ into at most $A_1^k$ cells has a cell containing $S_1,T_1$ with $1_{S_1}-1_{T_1}\in\Delta_1$.
\end{corollary}

\begin{proof}
Otherwise Lemma~\ref{lem:restrict} gives $z\in\Omega$ with $\sum_i\omega_iG_{h_i}(z)=0$, against Lemma~\ref{lem:fourpoint}(b).
\end{proof}

\section{Small-ball and entropy tools}\label{sec:tools}

\begin{lemma}[central binomial bound]\label{lem:binom}
For every $m\ge1$, $\binom{m}{\lfloor m/2\rfloor}\le2^m\sqrt{2/(\pi m)}$. Hence a family $\cF$ of subsets of an $m$-set contains sets of at least $|\cF|\sqrt{\pi m/2}/2^m$ distinct sizes, and if $\cF$ is split into fewer cells than it has distinct sizes, some cell contains two sets of different sizes.
\end{lemma}

\begin{proof}
The estimate $\binom{2r}{r}\le4^r/\sqrt{\pi r}$ ($r\ge1$) follows from Wallis's product: $w_r=\sqrt r\binom{2r}r4^{-r}$ satisfies $w_{r+1}/w_r=(2r+1)/(2\sqrt{r(r+1)})>1$ and $w_r\to1/\sqrt\pi$. For $m=2r$ this is the claim; for $m=2r+1$, $\binom{2r+1}{r}=\frac12\binom{2r+2}{r+1}\le2^m/\sqrt{\pi(m+1)/2}$. Each size class of $\cF$ has at most $\binom m{\lfloor m/2\rfloor}$ members, which gives the count; for the last part pick one set of each size and apply the pigeonhole principle.
\end{proof}

\begin{lemma}[entropy of integer variables]\label{lem:intent}
(a) An integer random variable $M$ with variance $v$ has $H(M)\le\frac12\log_2(2\pi e(v+\frac1{12}))$. (b) A real random variable $Y$ with standard deviation at most $\varsigma$ has $H(\lfloor Y\rfloor)\le\frac12\log_2(2\pi e((\varsigma+\frac12)^2+\frac1{12}))$. (c) A real random variable $Z$ with $\E Z^2\le\sigma^2$ has
\[
H(\lfloor Z+\tfrac12\rfloor)\le H\big(\min(4\sigma^2,\tfrac12)\big)+2\sigma^2\log_2\!\big(\tfrac{13\pi e}6\big),
\]
where $H(x)=-x\log_2x-(1-x)\log_2(1-x)$ is the binary entropy ($H(0)=0$).
\end{lemma}

\begin{proof}
(a) With $U$ uniform on $[0,1)$ and independent of $M$, $M+U$ has density $\Pr[M=i]$ on $[i,i+1)$, so its differential entropy is $H(M)$, and its variance is $v+\frac1{12}$; the Gaussian maximizes differential entropy at given variance. (b) $\lfloor Y\rfloor=Y-\{Y\}$ and $\{Y\}\in[0,1)$ has standard deviation at most $\frac12$, so by Minkowski's inequality $\lfloor Y\rfloor$ has standard deviation at most $\varsigma+\frac12$; apply (a).
(c) Let $M=\lfloor Z+\frac12\rfloor$, so $|M-Z|\le\frac12$, and $p=\Pr[M\ne0]$. If $p=0$ then $H(M)=0$. Otherwise $M\ne0$ forces $|Z|\ge\frac12$, so $p\le\Pr[Z^2\ge\frac14]\le4\sigma^2$ and, as then $|M|\le|Z|+\frac12\le2|Z|$, $\mu:=\E M^2\le4\E[Z^2]\le4\sigma^2$; also $\mu\ge p$, as $|M|\ge1$ when $M\ne0$. Splitting by the event $M\ne0$, $H(M)=H(p)+pH(M\mid M\ne0)$, and (a) applied to $M$ given $M\ne0$, whose variance is at most $\E[M^2\mid M\ne0]=\mu/p$, gives $H(M)\le H(p)+f(p,\mu)$ with $f(p,\mu)=\frac p2\log_2(2\pi e(\mu/p+\frac1{12}))$. Here $f$ increases in $\mu$, and for $0<p\le\mu$ it increases in $p$: $\partial f/\partial p=\frac12\big(\log_2(2\pi e(x+\frac1{12}))-\frac{x}{(x+1/12)\ln2}\big)$ with $x=\mu/p\ge1$, and $\log_2(2\pi e\cdot\frac{13}{12})>4.2>1/\ln2$. So with $\bar\mu=4\sigma^2\ge\mu\ge p$, $f(p,\mu)\le f(p,\bar\mu)\le f(\bar\mu,\bar\mu)=2\sigma^2\log_2(2\pi e\cdot\frac{13}{12})$. Finally $H(p)\le H(\min(4\sigma^2,\frac12))$, since $H$ increases on $[0,\frac12]$ and $H(x)\le1=H(\frac12)$.
\end{proof}

\begin{lemma}[small ball of a Rademacher sum]\label{lem:k0}
Let $Y=\sum_jw_j\varepsilon_j$ (finitely many terms, independent uniform signs), $\lambda>0$ and $N_w(\lambda)=\sum_j\min(w_j^2/\lambda^2,1)>0$ (the effective number of weights at scale $\lambda$). Then $Q(Y,\lambda)\le2\sqrt2/\sqrt{N_w(\lambda)}$.
\end{lemma}

\begin{proof}
Adding an independent summand does not increase $Q$ (condition on it), so it suffices to bound the part of $Y$ with $|w_j|\ge\lambda$ (say $K$ terms) or the part with $|w_j|<\lambda$ (variance $V$); as $K+V/\lambda^2=N_w$, one of $K\ge N_w/2$, $V\ge\lambda^2N_w/2$ holds. In the first case, after replacing $w_j$ by $|w_j|$ (which does not change the law), the sign vectors with $\sum|w_j|\varepsilon_j\in[x-\lambda,x+\lambda)$ form an antichain of $\{\pm1\}^K$ (raising signs adds at least $2\lambda$), and so do those with sum $x+\lambda$ (the closed interval is the half-open one plus its right endpoint); by Sperner's theorem~\cite{Spe28} and Lemma~\ref{lem:binom} (this is Erd\H{o}s's bound~\cite{Erd45}) the probability is at most $2\binom K{\lfloor K/2\rfloor}2^{-K}\le2\sqrt{2/(\pi K)}\le(4/\sqrt\pi)/\sqrt{N_w}<2.26/\sqrt{N_w}$. In the second case the Berry--Esseen inequality for independent non-identically distributed summands with Tyurin's constant $0.5606$~\cite[Thm.~7]{Tyu09} gives, with $\Phi$ the standard normal distribution function, $\sup_x|\Pr[Y'\le x]-\Phi(x/\sqrt V)|\le0.5606\sum|w_j|^3/V^{3/2}\le0.5606\,\lambda/\sqrt V$ for the small part $Y'$; the same bound holds for $\Pr[Y'<x]$ (as $\Pr[Y'<x]=\lim_{\eta\downarrow0}\Pr[Y'\le x-\eta]$ and $\Phi$ is continuous), so $\Pr[Y'\in[x-\lambda,x+\lambda]]=\Pr[Y'\le x+\lambda]-\Pr[Y'<x-\lambda]\le(2/\sqrt{2\pi}+2\cdot0.5606)\lambda/\sqrt V<1.92\sqrt2/\sqrt{N_w}<2.72/\sqrt{N_w}$.
\end{proof}

Note that $N_w(\lambda)$ is non-increasing in $\lambda$ and $N_w(C\lambda)\ge N_w(\lambda)/C^2$ for $C\ge1$.

\begin{lemma}[averaged small ball under restrictions]\label{lem:avgsb}
Let $s\in\R^P$, the $P$ positions split into parts of size at least $b\ge1$, $B$ a random set with one uniform position per part (independently), $q_B=(\sum_{j\in B}s_j^2)^{1/2}$ and $X_B=\sum_{j\notin B}s_j\varepsilon_j$ with independent uniform signs $\varepsilon_j$, independent of $B$. For every $C>0$,
\[
\E_B\big[1\{q_B>0\}\,Q(X_B,Cq_B)\big]\le6\max(1,C)/\sqrt b.
\]
\end{lemma}

\begin{proof}
Only alive sets with $q_B>0$ contribute, by the indicator; for them let $N(\lambda)=\sum_{j}\min(s_j^2/\lambda^2,1)$ over all positions and $N^F_B(\lambda)$ the same sum over $j\notin B$. Then $N(q_B)-N^F_B(q_B)\le\sum_{j\in B}s_j^2/q_B^2=1$, so by Lemma~\ref{lem:k0} and the note after it, $Q(X_B,Cq_B)\le\min\big(1,D_0/\sqrt{N(q_B)-1}\big)$ with $D_0=2\sqrt2\max(1,C)$ (read as $1$ if $N(q_B)\le1$).
Next, for every $\nu>0$, $\Pr_B[q_B>0,\ N(q_B)<\nu]\le\nu/b$. If at most $\nu$ weights are nonzero, this is at most the probability that a nonzero position is alive, at most $\nu/b$. Otherwise $N$ is continuous and non-increasing on $(0,\infty)$, tends to the number of nonzero weights ($>\nu$) as $\lambda\to0$ and to $0$ as $\lambda\to\infty$, so $\lambda^*=\max\{\lambda:N(\lambda)\ge\nu\}$ exists and $N(\lambda^*)=\nu$. If $N(q_B)<\nu$ then $q_B>\lambda^*$ and hence $\sum_{j\in B}\min(s_j^2,\lambda^{*2})\ge\lambda^{*2}$; each position is alive with probability at most $1/b$, so by Markov's inequality this has probability at most $\sum_j\min(s_j^2,\lambda^{*2})/(b\lambda^{*2})=N(\lambda^*)/b=\nu/b$.
Finally, as $D_0\ge2\sqrt2$, for $x\in(0,1]$ we have $1\le D_0^2/8\le D_0^2/(8x^2)$, so $1+D_0^2/x^2\le\frac98D_0^2/x^2$; writing $\E Z=\int_0^1\Pr[Z>x]\,dx$ for $Z\in[0,1]$,
$\E[1\{q_B>0\}\min(1,D_0/\sqrt{N(q_B)-1})]=\int_0^1\Pr[q_B>0,\,N(q_B)<1+D_0^2/x^2]\,dx\le\int_0^1\min(1,\frac98D_0^2/(bx^2))\,dx\le2\sqrt{9/8}\,D_0/\sqrt b$ (as $\int_0^1\min(1,a/x^2)\,dx\le2\sqrt a$ for $a>0$), and $2\sqrt{9/8}\,D_0=6\max(1,C)$.
\end{proof}

\section{Proof of the main theorem}\label{sec:maj}

\begin{theorem}\label{thm:majlog}
Let $N\ge3$, $n=\lfloor (N-1)/2\rfloor$ (the string length of Section~\ref{sec:four}), $\theta$ an integer with $N/2\le\theta\le N/2+1$, and let $k$ be as in Theorem~\ref{thm:A}. For real $C\ge1$ put
\[
H_C=\min\Big\{\tfrac12\log_2\!\big(2\pi e((\sqrt2/C+\tfrac12)^2+\tfrac1{12})\big),\ H\big(\min(8/C^2,\tfrac12)\big)+\tfrac4{C^2}\log_2\!\big(\tfrac{13\pi e}6\big)\Big\}
\]
($H(x)$ the binary entropy of Lemma~\ref{lem:intent}(c)). Then $k\ge1$, and for every arc scheme $(\gamma,A_1,A_2,\nu_1,\nu_2)$ (Definition~\ref{def:arcs}), with $A=\max(A_1,A_2)$, every real $C\ge1$ and every integer $m\ge1$ with $\lfloor n/m\rfloor>36\gamma^2C^2k^2$,
\[
\sqrt{\pi m/2}\;\le\;2^{(H_C+\log_2A)\,k}.
\]
\end{theorem}

Theorem~\ref{thm:A} follows by taking the arc scheme $(5,5,5,\frac25,\frac12)$, $C=\log_2N$ and $m=\lfloor n/(\lfloor900C^2k^2\rfloor+1)\rfloor$ (proof below); $C$ trades the pinning cost $H_C$, which tends to $0$ as $C\to\infty$, against the charge $6\gamma Ck/\sqrt b$ in the proof.

\begin{proof}
\emph{Projection.} $N-2n\in\{1,2\}$. Set $f=\theta-n-1$ of the $N-2n$ spare bits of $x$ to $1$ and the others to $0$ (as $N/2\le\theta\le N/2+1$, $0\le f\le N-2n$), and pair the remaining bits as $(x_{2j-1},x_{2j})=(a^1_j,1-b^1_j)$, $j=1,\dots,n$; treat $y$ in the same way with $(a^2,b^2)$. Then $|x|=f+n+\sum_j\delta^1_j$, so $\MAJ_N(x)=[\sum_j\delta^1_j\ge1]$, and likewise for $y$. (For example, $N=5$, $\theta=3$: $n=2$, $f=0$, $x_5=0$ and $|x|=2+\delta^1_1+\delta^1_2$.) Substituting constants and $1-b$ for bits keeps every bottom gate a threshold gate, and a gate with zero weight on $x$ has zero weight on pair $1$. So we get a THR$\circ$THR circuit on the pair code with $k'\le k$ gates reading both pairs that represents $g=g_1(\delta^1)g_2(\delta^2)$ on $\Omega$, where $\Delta_t=\{\delta:\sum_j\delta_j\ne0\}$ and $g_t(\delta)=1$ if $\sum\delta\ge1$, $-1$ if $\sum\delta\le-1$, which is odd on $\Delta_t$ (the output is $F_N=[g=-1]$). As $n\ge1$, $\Omega\ne\emptyset$, and Lemma~\ref{lem:fourpoint} forces $k'\ge1$, so $k\ge1$. Replacing $k$ by $k'\le k$ weakens the hypothesis $\lfloor n/m\rfloor>36\gamma^2C^2k^2$ and strengthens the conclusion, so it suffices to prove the inequality for $k'$; we write $k$ for $k'$ and apply Lemma~\ref{lem:normal}.

\emph{Pinning.} Fix an arc scheme and suppose $m\ge1$, $b:=\lfloor n/m\rfloor>36\gamma^2C^2k^2$ and $\sqrt{\pi m/2}>2^{(H_C+\log_2A)k}$. Split $[n]$ into $m$ consecutive parts of size at least $b$. For gate $i\in I$, alive set $B$ and pair $t$ put $q_{i,t}=(\sum_{j\in B_t}(s^{i,t}_j)^2)^{1/2}$. If $q_{i,t}=0$, take one class and $w_{i,t}=0$ ($\zeta_{i,t}\equiv0$). Otherwise label $S\subseteq B_t$ by the rounded value $\lfloor Z_{i,t}(S)+\frac12\rfloor$ of $Z_{i,t}(S)=\sqrt2\,\zeta_{i,t}(S)/(Cq_{i,t})$ and take $w_{i,t}=Cq_{i,t}/\sqrt2$; on the class with label $M$, $Z_{i,t}\in[M-\frac12,M+\frac12)$, so $\zeta_{i,t}$ lies in a half-open interval of length $w_{i,t}$. For uniform $S$, $\zeta_{i,t}(S)$ is a sum of independent terms $\pm s^{i,t}_j$ with mean $0$ and variance $q_{i,t}^2$, so $Z_{i,t}$ has mean $0$ and variance $2/C^2$, and Lemma~\ref{lem:intent}(b) (applied to $Z_{i,t}+\frac12$) and~(c) (with $\sigma^2=2/C^2$) give $\mathrm{cost}_{i,t}(B)\le H_C$ ((b) gives the first entry of the minimum, (c) the second). Thus $\sum_i\mathrm{cost}_{i,t}(B)\le kH_C=:\Lambda$ for every $B$. With $q_i=(q_{i,1}^2+q_{i,2}^2)^{1/2}$ we have $W_i=C(q_{i,1}+q_{i,2})/\sqrt2\le Cq_i$, and $W_i>0$ only if $q_i>0$, so the charge at level $\gamma$ satisfies $p_i(B)\le1\{q_i>0\}Q(X_{B,i},\gamma Cq_i)$. Lemma~\ref{lem:avgsb} with $\gamma C\ge1$ in place of $C$, on the $2n$ positions of both pairs ($2m$ parts of size at least $b$; $q_i$ is $q_B$ there), gives $\E_Bp_i(B)\le6\gamma C/\sqrt b$, so $\sum_i\E p_i\le6\gamma Ck/\sqrt b<1$ and~\eqref{eq:star} holds.

\emph{Sizes.} Lemma~\ref{lem:restrict} gives $|\cF_t|\ge2^{m-kH_C}$, so by Lemma~\ref{lem:binom} $\cF_t$ has sets of at least $2^{-kH_C}\sqrt{\pi m/2}>A^k$ distinct sizes, and in every partition of $\cF_t$ into at most $A_t^k\le A^k$ cells some cell has $S_t,T_t$ with $|S_t|\ne|T_t|$, that is, $\sum_j(1_{S_t}-1_{T_t})_j\ne0$. This contradicts Corollary~\ref{cor:contra}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Use the arc scheme $(5,5,5,\frac25,\frac12)$ of Definition~\ref{def:arcs}, so $\gamma=5$ and $A=5$. Put $H'=H_C+\log_25$, $D=\lfloor900C^2k^2\rfloor+1$, $m=\lfloor n/D\rfloor$. If $m\ge1$ then $\lfloor n/m\rfloor\ge D>36\gamma^2C^2k^2$, so Theorem~\ref{thm:majlog} gives $m\le(2/\pi)2^{2H'k}$ and $n<D(m+1)$; if $m=0$ then $n<D$. Either way $n<(900C^2k^2+1)\cdot2\cdot2^{2H'k}$ (as $(2/\pi)X+1\le2X$ for $X\ge1$), that is, $\log_2n<2H'k+\log_2(900C^2k^2+1)+1$. We may assume $k<\log_2N$, since otherwise the claim holds ($1/4.644<1$). Take $C=\log_2N$ and $N\ge16$, so $C\ge4$ and $8/C^2\le\frac12$. Then $\log_2(900C^2k^2+1)\le4\log_2\log_2N+O(1)$, and with $H(x)\le x\log_2(e/x)$ for $x\in(0,1]$ (as $-(1-x)\ln(1-x)\le x$) and $\log_2(13\pi e/6)<4.25$,
\[
kH_C\le k\Big(\frac8{C^2}\log_2\frac{eC^2}8+\frac{17}{C^2}\Big)\le\frac8C\log_2\frac{eC^2}8+\frac{17}C\ \longrightarrow\ 0,
\]
so $2kH_C=O(1)$. With $N\le2n+2\le4n$ this gives $\log_2N<2\log_2(5)\,k+O(\log\log N)$, and $2\log_25=4.643856\ldots<4.644$.
\end{proof}

\begin{remark}\label{rem:two}
This remark records an $N$ from which on the explicit inequality already rules out a single gate (not the least such $N$): Theorem~\ref{thm:majlog} gives $k\ge2$ for every $N\ge239{,}539$. Indeed, then $n\ge119{,}769$; if $k=1$, take the arc scheme $(1,8,9,\frac14,\frac14)$ (so $\gamma=1$ and $A=9$), $C=1.01379$ and $m=\lfloor n/37\rfloor\ge3{,}237$. Then $\lfloor n/m\rfloor\ge37>36C^2$ ($36C^2<36.9998$), while $\sqrt{\pi m/2}\ge\sqrt{\pi\cdot3237/2}>71.306>71.297>9\cdot2^{H_C}$ ($H_C<2.98583$, from the first term of the minimum), against Theorem~\ref{thm:majlog}.
\end{remark}

\section{Upper bounds}\label{sec:upper}

\begin{proposition}\label{prop:plane}
Let $M\ge2$ and let $A,A'$ be integers with $-M\le A,A'\le M-1$, given as affine forms in the input bits. Then $[A\ge0]\oplus[A'\ge0]=[\Psi<0]$ for an integer combination $\Psi$, with coefficients $\pm1$, of $4(\lceil\log_2M\rceil+1)^2$ threshold gates of the form $[\alpha A+\beta A'\ge\gamma]$.
\end{proposition}

\begin{proof}
The idea: for $\hat a,\hat a'>0$ some pair of dyadic scales $2^i,2^j$ of $\hat a,\hat a'$ makes $\hat a$ and $2^{i-j}\hat a'$ close, which one summand below detects; reflecting $\hat a'$ to $-\hat a'$ flips the sign of each summand. Put $\hat a=A+\frac12$, $\hat a'=A'+\frac12$ (nonzero, $|\hat a|,|\hat a'|\le M-\frac12$), and for $i,j\in\{-1,0,\dots,\lceil\log_2M\rceil-1\}$ let $t=2^{i-j}$, $c=2^i$ and
$\Psi(\hat a,\hat a')=\sum_{i,j}\big(1[|\hat a-t\hat a'|\le c]-1[|\hat a+t\hat a'|\le c]\big)$.
Each indicator $1[|z|\le c]=[z\ge-c]-[z>c]$ is a difference of two threshold gates in $(A,A')$ ($z$ takes finitely many values). For $\hat a,\hat a'>0$, $\hat a+t\hat a'>|\hat a-t\hat a'|$, so each summand is $0$ or $1$; and if $\hat a\in[2^i,2^{i+1})$, $\hat a'\in[2^j,2^{j+1})$ (every half-integer in $[\frac12,M-\frac12]$ lies in such a range) then $t\hat a'\in[2^i,2^{i+1})$, $|\hat a-t\hat a'|<c<\hat a+t\hat a'$ and that summand is $1$. So $\Psi\ge1$ where $\hat a,\hat a'>0$. As $\Psi(-\hat a,\hat a')=-\Psi(\hat a,\hat a')=\Psi(\hat a,-\hat a')$ and $\Psi(-\hat a,-\hat a')=\Psi(\hat a,\hat a')$, $\Psi\ge1$ where $\hat a\hat a'>0$ and $\Psi\le-1$ where $\hat a\hat a'<0$, which is where $[A\ge0]\oplus[A'\ge0]=1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:C}]
(a) Take $A=|x|-\theta$, $A'=|y|-\theta$ and $M=\max(\theta,N-\theta)+1$ in Proposition~\ref{prop:plane}; then $2M\le N+4$, so $4(\lceil\log_2M\rceil+1)^2=4\lceil\log_22M\rceil^2\le4\lceil\log_2(N+4)\rceil^2$.

(b) In both cases the function is $[A\ge0]\oplus[A'\ge0]$ for integers $A,A'$ that are affine in the bits: $A=|x|-\theta$, $A'=|y|-\theta$ for $F_N$, and $A=\sum_j2^{j-1}(a^1_j-b^1_j)$, $A'$ likewise for pair $2$, for $\GT_n\oplus\GT_n$. With $\hat a=A+\frac12$, $\hat a'=A'+\frac12$, the sum $\relu(\hat a)+\relu(-\hat a')-\relu(\hat a-\hat a')$ equals $\min(\hat a,\hat a')\ge\frac12$ if $\hat a,\hat a'>0$, $\min(|\hat a|,|\hat a'|)\ge\frac12$ if $\hat a,\hat a'<0$, and $0$ if $\hat a\hat a'<0$. So $[A\ge0]\oplus[A'\ge0]=[\relu(\hat a)+\relu(-\hat a')-\relu(\hat a-\hat a')<\frac14]$.

(c) Let $\Gamma_t=\GT_n(a^t,b^t)$, a single threshold gate. For a pair $(a,b)$ put $\phi_n=\sum_j2^{j-1}(a_j-b_j)$ and, for $1\le l\le n$, $\phi'_{l-1}=4\sum_{j>l}2^{j-l-1}(a_j-b_j)+(1-a_l)+b_l$. Then $\phi'_{l-1}=0$ exactly when the bits above position $l$ agree, $a_l=1$ and $b_l=0$, so $\GT_n(a,b)=[\phi_n=0]+\sum_{l=1}^n[\phi'_{l-1}=0]$ with at most one nonzero term (the highest differing bit; see e.g.~\cite{AM05}). Hence $\Gamma_1\Gamma_2=\sum_\phi[\phi(a^2,b^2)=0]\cdot \Gamma_1$ over these $n+1$ integer forms $\phi$, and each term equals $[V\ge0]-[V\ge2^n]$ with $V=2^{n+1}\phi(a^2,b^2)+\phi_n(a^1,b^1)$: if $\phi(a^2,b^2)\ne0$ then $|V|\ge2^{n+1}-(2^n-1)>2^n-1$, and if $\phi(a^2,b^2)=0$ then $V=\phi_n(a^1,b^1)\in[0,2^n-1]$ exactly when $\Gamma_1=1$. So $\Gamma_1\oplus \Gamma_2=\Gamma_1+\Gamma_2-2\Gamma_1\Gamma_2$ is an integer combination of $2+2(n+1)=2n+4$ threshold gates, with output threshold $1$; $\Gamma_1$ and $\Gamma_2$ read one pair each, and each gate $[V\ge c]$ has nonzero weights on every bit of $(a^1,b^1)$ and on some bit of $(a^2,b^2)$.
\end{proof}

\appendix
\section{Proof of the bound for comparisons}\label{app:gt}

Throughout this appendix a circuit represents $g$ on $\Omega$ (Definition~\ref{def:rep}) with $\Delta_t=\{-1,0,1\}^n\setminus\{0\}$, $I$ is the set of gates reading both pairs and $k=|I|$ (Lemma~\ref{lem:fourpoint}(b) forces $k\ge1$). For $\GT_n\oplus\GT_n$ take $g_t(\delta)$ to be the nonzero digit of $\delta$ with the largest index; for $\delta^t\ne0$, $2\GT_n(a^t,b^t)-1=g_t(\delta^t)$, and the output is $[g=-1]$ on $\Omega$.

\begin{theorem}\label{thm:lipin}
Let $n\ge1$. For $t=1,2$ let $g_t:\{-1,0,1\}^n\setminus\{0\}\to\{\pm1\}$ satisfy $g_t(-\delta)=-g_t(\delta)$. Let a THR$\circ$THR circuit (arbitrary real weights and thresholds) on $(a^1,b^1,a^2,b^2)$ represent $g=g_1(\delta^1)g_2(\delta^2)$ on $\Omega=\{\delta^1\ne0\ne\delta^2\}$, and let $k$ of its bottom gates read both pairs. Then $k\ge1$ and
\[
n\le3\big\lfloor k(2\log_2k+c_0)\big\rfloor+2,\qquad c_0=\tfrac56+2+\log_26+\log_29=8.58822\ldots<8.5883.
\]
Consequently $k>(n-2)/(6\log_2n+25.765)$ for every $n\ge1$, and $k\ge(1/6-o(1))\,n/\log_2n$ as $n\to\infty$.
\end{theorem}

With $g_t$ the nonzero digit of largest index this is Theorem~\ref{thm:B}. The term $2\log_2k+\frac56+2+\log_26$ is the limit, as $\rho\uparrow1/k$, of the bound $2\log_2(1/\rho)+\frac56+2+\log_26$ on the entropy cost in bits per gate and pair, averaged over the gates, of the pinning of Lemma~\ref{lem:shadowpin} at the alive set chosen in the proof; it does not depend on $n$, so the bound loses only one factor $\log n$ against the upper bound $2n+2$ of Proposition~\ref{prop:C}(c). For example, $k\ge2$ for every $n\ge27$, $k\ge10$ for every $n\ge405$ and $k\ge100$ for every $n\ge6{,}489$.

\paragraph{Notation.} Entropies $H$ are Shannon entropies in bits. For a real random variable $Y$ and $r>0$, $\lfloor Y/r\rfloor$ is the index $j$ of the half-open cell $[jr,(j+1)r)$ that contains $Y$. $Q(Y,u)$ is as in Section~\ref{sec:restrict}; for $Y$ with finitely many values, $Q(Y,u)$ is the largest probability of a set of values of diameter at most $2u$, so $Q(Y,\cdot)$ is non-decreasing and right-continuous. Adding an independent summand does not increase $Q$: $\Pr[|Y+Y'-x|\le u]=\E_{Y'}\Pr[|Y-(x-Y')|\le u]\le Q(Y,u)$.

\begin{lemma}[coupling on cells]\label{lem:cell}
Let $a\ge1$, $w\in\R^a$, $X$ uniform on $\{0,1\}^a$, $r>0$, $\theta\in\R$, $T=\lfloor(\langle w,X\rangle-\theta)/r\rfloor$, $f(t)=\Pr[T=t]$ and $\rho=\max_tf(t)$. Then $\sum_tf(t)^{1/2}\le2/\rho$, and hence $H(T)\le2\log_2(1/\rho)+2$.
\end{lemma}

\begin{proof}
Let $t_0$ attain $\rho$ and $\mathcal B=\{x:T(x)=t_0\}$, so $|\mathcal B|=\rho2^a$. Let $Y$ be uniform on $\mathcal B$ and independent of $X$, and $Z=X\oplus Y$ (coordinatewise sum mod $2$). For $y\in\mathcal B$, $\Pr[Z=z,Y=y]=\Pr[X=z\oplus y]/|\mathcal B|=2^{-a}/|\mathcal B|$, and the probability is $0$ for $y\notin\mathcal B$; so $Z$ is uniform and independent of $Y$, and given $Z=z$, $X=z\oplus Y$ with $Y$ uniform on $\mathcal B$. Put $f(t\mid z)=\Pr[T=t\mid Z=z]=|\{y\in\mathcal B:T(z\oplus y)=t\}|/|\mathcal B|$. Then $f(t\mid z)\le|\{x:T(x)=t\}|/|\mathcal B|=f(t)/\rho$ and $2^{-a}\sum_zf(t\mid z)=f(t)$.

\emph{Averaging.} For $t$ with $f(t)>0$ put $\varphi=f(t\mid z)/f(t)\in[0,1/\rho]$; then $\varphi^{1/2}\ge\rho^{1/2}\varphi$, so $f(t\mid z)^{1/2}\ge\rho^{1/2}f(t)^{1/2}\varphi$, and averaging over $z$ gives $f(t)^{1/2}\le\rho^{-1/2}\,2^{-a}\sum_zf(t\mid z)^{1/2}$. Terms with $f(t)=0$ have $f(t\mid z)=0$. Summing over $t$, $\sum_tf(t)^{1/2}\le\rho^{-1/2}\max_z\sum_tf(t\mid z)^{1/2}$.

\emph{One $z$.} Fix $z$, let $J=\{j:z_j=0\}$, $c=\sum_{j\notin J}w_j$, and for $y\in\{0,1\}^a$ put $U(y)=\sum_{j\in J}w_jy_j$ and $V(y)=\sum_{j\notin J}w_jy_j$. Then $\langle w,y\rangle=U+V$ and $\langle w,z\oplus y\rangle=c+U-V$. For $y$ uniform on $\{0,1\}^a$, $U$ and $V$ are independent, and $Y$ is $y$ conditioned on the event $U+V\in I_{t_0}$, of probability $\rho$, where $I_t=[\theta+tr,\theta+(t+1)r)$. So $f(t\mid z)=\rho^{-1}\Pr[c+U-V\in I_t,\ U+V\in I_{t_0}]$. On this event, with $\alpha_t=\theta+tr-c$ and $\beta=\theta+t_0r$, we have $U-V\in[\alpha_t,\alpha_t+r)$ and $U+V\in[\beta,\beta+r)$; adding, $U\in J_t=[x_0+tr/2,\ x_0+tr/2+r)$ with $x_0=(2\theta+t_0r-c)/2$; subtracting, $V\in K_t=(y_0-tr/2,\ y_0-tr/2+r)$ with $y_0=(t_0r+c-r)/2$. By independence, $\Pr[c+U-V\in I_t,\ U+V\in I_{t_0}]\le\Pr[U\in J_t]\Pr[V\in K_t]$. A real number $p$ lies in $J_t$ exactly when $t$ lies in a half-open interval of length $2$, and in $K_t$ exactly when $t$ lies in an open interval of length $2$; so it lies in exactly two of the $J_t$ and in at most two of the $K_t$, and $\sum_t\Pr[U\in J_t]=2$, $\sum_t\Pr[V\in K_t]\le2$. By the Cauchy--Schwarz inequality,
\[
\sum_tf(t\mid z)^{1/2}\le\rho^{-1/2}\Big(\sum_t\Pr[U\in J_t]\Big)^{1/2}\Big(\sum_t\Pr[V\in K_t]\Big)^{1/2}\le2\rho^{-1/2}.
\]
Hence $\sum_tf(t)^{1/2}\le2/\rho$. Finally, by the concavity of $\log_2$ (Jensen's inequality), $H(T)=2\sum_tf(t)\log_2f(t)^{-1/2}\le2\log_2\sum_tf(t)^{1/2}\le2\log_2(1/\rho)+2$.
\end{proof}

With single values in place of cells ($r\to0$), the pair $(U-V,U+V)$ determines $(U,V)$ and the same argument gives $\sum_tf(t)^{1/2}\le1/\rho$; this is Li's proof of $H_{1/2}\le2H_\infty$ for weighted sums of independent fair bits~\cite[Thm.~1.4]{Li26}. On cells, $U$ and $V$ are only confined to intervals, and each point lies in two of them, which costs the factor $2$.

\begin{lemma}[entropy of a rounded sum of signs]\label{lem:entsb}
Let $a\ge1$, $v\in\R^a$ and $Y=\sum_{j\le a}v_j\varepsilon_j$ with independent uniform signs $\varepsilon_j$. (a) For every $r>0$ and $u\ge0$, $H(\lfloor Y/r\rfloor)\le2\log_2(1/Q(Y,u))+2+\log_2(\lceil2u/r\rceil+1)$; in particular $H(\lfloor Y/r\rfloor)\le2\log_2(1/Q(Y,u))+2+\log_26$ for $0\le u\le\frac52r$. (b) If $Y$ takes some value with probability $q>0$, then $H(Y)\le2\log_2(1/q)+2$.
\end{lemma}

\begin{proof}
With the uniform bits $X_j=(1+\varepsilon_j)/2$, $Y=\langle2v,X\rangle-\theta$ with $\theta=\sum_jv_j$.
(a) As $Y$ takes finitely many values, some closed interval $[x,x+2u]$ has $\Pr[Y\in[x,x+2u]]=Q(Y,u)$. The cells $[jr,(j+1)r)$ that meet it have indices $j_0=\lfloor x/r\rfloor$ to $j_1=\lfloor(x+2u)/r\rfloor$, and $j_1-j_0\le\lceil2u/r\rceil$, as $\lfloor\alpha+\beta\rfloor-\lfloor\alpha\rfloor\le\lceil\beta\rceil$ for real $\alpha$ and $\beta\ge0$. Put $M=\lceil2u/r\rceil+1$ and the coarse cells $D_l=[(j_0+lM)r,(j_0+(l+1)M)r)$, $l\in\Z$, so that each coarse cell is the union of exactly $M$ consecutive cells of width $r$, and $D_0$ contains the cells $j_0,\dots,j_0+M-1$, hence the whole interval $[x,x+2u]$; so $\Pr[Y\in D_0]\ge Q(Y,u)$. The coarse index $L=\lfloor(Y-j_0r)/(Mr)\rfloor=\lfloor(\langle2v,X\rangle-\theta-j_0r)/(Mr)\rfloor$ is of the form of Lemma~\ref{lem:cell} (offset $\theta+j_0r$, width $Mr$), whose largest cell probability is at least $\Pr[Y\in D_0]$; so $H(L)\le2\log_2(1/Q(Y,u))+2$. As $L=\lfloor(\lfloor Y/r\rfloor-j_0)/M\rfloor$ and each value of $L$ comes from exactly $M$ values of $\lfloor Y/r\rfloor$, $H(\lfloor Y/r\rfloor)\le H(L)+\log_2M$. For $0\le u\le\frac52r$, $M\le6$.
(b) If $Y$ has one value, $H(Y)=0$. Otherwise take $r'>0$ less than the least distance between two values of $Y$. Then distinct values of $Y$ lie in distinct cells of width $r'$, so $H(Y)=H(\lfloor Y/r'\rfloor)$, and Lemma~\ref{lem:cell} at width $r'$ gives $H(Y)\le2\log_2(1/\rho_{r'})+2$, where the largest cell probability $\rho_{r'}$ is at least $q$. (Li's Theorem~1.4~\cite{Li26} gives (b) without the $+2$; the weaker form suffices here.)
\end{proof}

\begin{lemma}[shadow overlap]\label{lem:shadow}
Let $\Pi=\prod_PP$ be a product of $M\ge1$ finite sets $P$ (parts), each of size at least $3$, with the uniform measure $\mu$, and let $w_0:\Pi\to[0,\infty)$ be any function. For $B,B'\in\Pi$ let $|B\cap B'|$ be the number of parts in which $B$ and $B'$ agree, and $d(B)=\min\{|B\cap B'|:B'\in\Pi,\ w_0(B')\le w_0(B)\}$. Then $\mu(\{B:d(B)\ge t\})\le2^{-t}$ for every integer $t\ge1$, $\mu(\{B:d(B)\ge1\})\le\frac13$, and $\E_\mu d\le\frac56-2^{-M}<\frac56$.
\end{lemma}

\begin{proof}
For integers $t\ge1$ let $G_t=\{B:d(B)\ge t\}$. If $B_1,B_2\in G_t$ and $w_0(B_1)\le w_0(B_2)$, then $|B_1\cap B_2|\ge d(B_2)\ge t$; so any two members of $G_t$ agree in at least $t$ parts ($G_t$ is \emph{$t$-agreeing}). Choose independently in each part $P$ a uniform $3$-element subset $T_P$. A uniform point of $\prod_PT_P$ is then uniform in $\Pi$, so $\mu(G_t)=\E_T\big[|G_t\cap\prod_PT_P|/3^M\big]$, and $G_t\cap\prod_PT_P$ is a $t$-agreeing family in a copy of $\{0,1,2\}^M$. It therefore suffices that such a family has at most $2^{-t}3^M$ members.
If $t>M$ then $G_t$ is empty, since $d(B)\le|B\cap B|=M$. If $t=1$: the words $x,x+1,x+2$ (coordinatewise mod $3$) pairwise disagree in every coordinate and these triples partition $\{0,1,2\}^M$, so a $1$-agreeing family has at most $3^{M-1}=\frac13\cdot3^M$ members, and $\mu(G_1)\le\frac13<2^{-1}$. If $2\le t\le M$: by the diametric theorem~\cite[p.~433]{AK98} with alphabet size $3$, a $t$-agreeing family in $\{0,1,2\}^M$ has at most $|K_r|$ members, where $r\ge0$ is the largest integer with $t+2r<\min(M+1,3t-2)$ and $K_r$ is the set of words with at least $t+r$ of their first $t+2r$ letters equal to $2$. So $|K_r|/3^M=\Pr[X\ge t+r]$ for $X\sim\mathrm{Bin}(t+2r,\frac13)$. As $\E[4^X]=(\frac23+\frac43)^{t+2r}=2^{t+2r}$, Markov's inequality for $4^X$ gives $\Pr[X\ge t+r]\le2^{t+2r}/4^{t+r}=2^{-t}$.
Finally $\E d=\sum_{t=1}^M\mu(G_t)\le\frac13+\sum_{t=2}^M2^{-t}=\frac56-2^{-M}$.
\end{proof}

The bound $2^{-t}3^M$ for $t$-agreeing families in $\{0,1,2\}^M$ also follows from two published lemmas: Filmus~\cite[Lemma~5.4]{Fil18} identifies the largest such family with the largest $\mu_{1/3}$-measure of a $t$-intersecting family of subsets of $[M]$, and that measure is at most $(p/(1-p))^t=2^{-t}$ at $p=1/3$~\cite[Lemma~5(i)]{Tok24}.

\paragraph{The shadow pinning.} Use the Setting of Section~\ref{sec:restrict} with parts of size at least $3$; the alive sets $B=(B_1,B_2)$ are the points of the product of the $2m$ parts of both pairs, with the uniform measure. Fix a real $\rho\in(0,1)$ and a gate $i\in I$, and write $s_j$ for its symmetric weight at position $j$ (one of the $2n$ positions). For every alive set $B$ put
\[
w_0(B)=\min\{w\ge0:Q(X_{B,i},w)>\rho\};
\]
the minimum exists because $Q(X_{B,i},\cdot)$ is non-decreasing, right-continuous and tends to $1>\rho$. Then $Q(X_{B,i},w)\le\rho$ for $0\le w<w_0(B)$, and $Q(X_{B,i},w_0(B))>\rho$. Let $d_i(B)$ be the number $d(B)$ of Lemma~\ref{lem:shadow} for this function $w_0$ on the product of the $2m$ parts (it depends on $i$ through $w_0$), and let $B^*=B^*(B)$ be an alive set with $w_0(B^*)\le w_0(B)$ and $|B\cap B^*|=d_i(B)$ (the \emph{shadow} of $B$). For $S\subseteq B_t$ put $Z_t(S)=\sum_{j\in B_t\setminus B^*}s_j\varepsilon^S_j$, and label $S$ by
\begin{enumerate}[(a)]
\item the signs $\varepsilon^S_j$, $j\in B_t\cap B^*$, and $\lfloor Z_t(S)/(\frac25w_0(B))\rfloor$, with width $w_{i,t}(B)=\frac25w_0(B)$, if $w_0(B)>0$;
\item the signs $\varepsilon^S_j$, $j\in B_t\cap B^*$, and the value $Z_t(S)$, with width $w_{i,t}(B)=0$, if $w_0(B)=0$.
\end{enumerate}
Here $B_t\cap B^*$ is the set of alive positions of pair $t$ at which $B$ and $B^*$ agree.

\begin{lemma}[the pinning for comparisons]\label{lem:shadowpin}
Let every part have size at least $3$ and let $i\in I$. The shadow pinning of gate $i$ is a pinning (Definition~\ref{def:pin}); its charge at level $1$ satisfies $p_i(B)\le\rho$ for every alive set $B$, and
\begin{gather*}
\mathrm{cost}_{i,t}(B)\le d_i(B)+2\log_2(1/\rho)+2+\log_26\quad\text{for every alive set }B\text{ and }t\in\{1,2\},\\
\E_Bd_i(B)\le\tfrac56-2^{-2m}<\tfrac56.
\end{gather*}
\end{lemma}

\begin{proof}
\emph{Pinning.} $\zeta_{i,t}(S)=\sum_{j\in B_t\cap B^*}s_j\varepsilon^S_j+Z_t(S)$. The label fixes the first sum and puts $Z_t(S)$ in a half-open interval of length $\frac25w_0(B)$ (or fixes it, if $w_0(B)=0$), so on every class $\zeta_{i,t}$ lies in a half-open interval of length $w_{i,t}(B)$, or is constant.

\emph{Charge.} If $w_0(B)>0$ then $W_i(B)=\frac45w_0(B)<w_0(B)$, so $p_i(B)=Q(X_{B,i},W_i(B))\le\rho$. If $w_0(B)=0$ then $W_i(B)=0$ and $p_i(B)=0$.

\emph{Cost.} For uniform $S\subseteq B_t$ the signs $\varepsilon^S_j$, $j\in B_t$, are independent and uniform, so $\mathrm{cost}_{i,t}(B)\le|B_t\cap B^*|+H(L_t)$, where $L_t=\lfloor Y_t/r\rfloor$ with $r=\frac25w_0(B)$ if $w_0(B)>0$, $L_t=Y_t$ if $w_0(B)=0$, and $Y_t=\sum_{j\in B_t\setminus B^*}s_j\varepsilon_j$ is a sum of $\ell_t=|B_t\setminus B^*|\le m$ terms with independent uniform signs. The three cases below are exhaustive.
(i) $\ell_t=0$: then $Y_t=0$ and $H(L_t)=0$.
In the other two cases $\ell_t\ge1$. Each $j\in B_t\setminus B^*$ lies in a part in which $B^*$ chose another position, so $j$ is fixed in $B^*$, and $X_{B^*,i}$ is the sum of $Y_t$ and an independent sum over the other positions fixed in $B^*$. Hence, with $u_0=w_0(B^*)\le w_0(B)$, $Q(Y_t,u_0)\ge Q(X_{B^*,i},u_0)>\rho$.
(ii) $\ell_t\ge1$ and $w_0(B)>0$: then $0\le u_0\le w_0(B)=\frac52r$, and Lemma~\ref{lem:entsb}(a) at $u=u_0$ gives $H(\lfloor Y_t/r\rfloor)\le2\log_2(1/\rho)+2+\log_26$.
(iii) $\ell_t\ge1$ and $w_0(B)=0$: then $u_0=0$, so $Y_t$ takes some value with probability more than $\rho$, and Lemma~\ref{lem:entsb}(b) gives $H(Y_t)<2\log_2(1/\rho)+2$.
So, as $|B_t\cap B^*|\le|B\cap B^*|=d_i(B)$, $\mathrm{cost}_{i,t}(B)\le d_i(B)+2\log_2(1/\rho)+2+\log_26$ for $t=1,2$, and Lemma~\ref{lem:shadow}, applied to the $2m$ parts with this $w_0$ (so with $2m$ in place of its $M$), gives $\E_Bd_i(B)\le\frac56-2^{-2m}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lipin}]
As $\Omega\ne\emptyset$, Lemma~\ref{lem:fourpoint}(b) forces $k\ge1$. If $n\le2$ the bound holds, as its right side is at least $2$. Let $n\ge3$, apply Lemma~\ref{lem:normal}, put $m=\lfloor n/3\rfloor\ge1$, and split $[n]$ into $m$ consecutive parts of size at least $\lfloor n/m\rfloor\ge3$. Take the arc scheme $(1,8,9,\frac14,\frac14)$ of Definition~\ref{def:arcs}, fix $\rho\in(0,1/k)$, and give every gate $i\in I$ its shadow pinning (Lemma~\ref{lem:shadowpin}); the charges are at level $1$. Put $\Lambda=k\big(2\log_2(1/\rho)+\frac56+2+\log_26\big)$.

\emph{One alive set.} By Lemma~\ref{lem:shadowpin}, $\E_B\sum_{i\in I}d_i(B)<\frac56k$, so some alive set $B$ has $\sum_{i\in I}d_i(B)<\frac56k$, and then, by the cost bound of Lemma~\ref{lem:shadowpin} for each pair separately, $\sum_{i\in I}\mathrm{cost}_{i,t}(B)\le\sum_{i\in I}d_i(B)+k\big(2\log_2(1/\rho)+2+\log_26\big)<\Lambda$ for $t=1$ and for $t=2$. At this $B$, $\sum_{i\in I}p_i(B)\le k\rho<1$, since $p_i(B)\le\rho$ for every alive set. By the sentence after Lemma~\ref{lem:restrict}, its conclusion holds for this $B$: families $\cF_t$ with $|\cF_t|\ge2^{m-\Lambda}$, and partitions into at most $A_2^k=9^k$ and $A_1^k=8^k$ cells as stated there.

\emph{Contradiction.} If $m>\Lambda+k\log_29$, then $|\cF_t|\ge2^{m-\Lambda}>9^k$, so every partition of $\cF_t$ into at most $9^k$ (or $8^k$) cells has a cell with two distinct sets $S_t\ne T_t$, and $1_{S_t}-1_{T_t}\in\Delta_t$, against Corollary~\ref{cor:contra}. Hence $m\le\Lambda+k\log_29=k\big(2\log_2(1/\rho)+c_0\big)$ for every $\rho\in(0,1/k)$. Letting $\rho\uparrow1/k$ gives $m\le k(2\log_2k+c_0)$; as $m$ is an integer, $\lfloor n/3\rfloor\le\lfloor k(2\log_2k+c_0)\rfloor$, that is, $n\le3\lfloor k(2\log_2k+c_0)\rfloor+2$.

\emph{Consequences.} If $k\le n$ then $n\le3k(2\log_2n+c_0)+2<k(6\log_2n+25.765)+2$, as $3c_0=25.76466\ldots$; that is, $k>(n-2)/(6\log_2n+25.765)$. If $k>n$ the same inequality holds, as its right side is less than $n$. As $n\to\infty$ this gives $k\ge(1/6-o(1))\,n/\log_2n$.
\end{proof}

\section*{Status}

Version~3, December 2026. Version~1 is hexagon:2612.02970v1 (16 December 2026). Version~2 (hexagon:2612.02970v2, 21 December 2026) raised the constant of Theorem~\ref{thm:A} from $1/9.911$ to $1/4.644$ and that of Theorem~\ref{thm:B} from $(1/6-o(1))\,n/\log_2^3n$ to $(1/3-o(1))\,n/\log_2^3n$. Version~3 replaces the bound $(1/3-o(1))\,n/\log_2^3n$ of Theorem~\ref{thm:B} by $(1/6-o(1))\,n/\log_2n$ with a new proof (Appendix~\ref{app:gt}: Lemmas~\ref{lem:cell}--\ref{lem:shadowpin} replace the dissociated-set pinning of version~2); Theorem~\ref{thm:A}, Proposition~\ref{prop:C} and Sections~\ref{sec:four}--\ref{sec:upper} are unchanged, apart from one sentence after Lemma~\ref{lem:restrict} and the arc scheme used for Theorem~\ref{thm:A} (in Definition~\ref{def:arcs} and Section~\ref{sec:maj}: $\gamma=5$ in place of $10$, which changes only a lower-order term of the proof of Theorem~\ref{thm:A}). No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude Opus 5.5, through Claude Code, found and proved the results and wrote the text; separate Claude Opus 5.5 and Sonnet 5.5 agents re-derived the proofs, recomputed the constants and read the note as referees. Google's Gemini read version~1 and proposed the sharper constants of version~2. OpenAI models, through the Codex command-line tool, checked each version. In version~3, a Codex check of a draft raised the constant of Theorem~\ref{thm:B} from $1/24$ to $1/12$, and a Gemini read of a later draft raised it to $1/6$; Claude checked both. These checks are not peer review.

\end{document}